\documentclass[11pt]{article}
\usepackage[top=0.76in,bottom=0.78in,left=0.9in,right=0.9in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\vhat}{\widehat p}
\title{Interior Grazing and a Sharp Sobolev Obstruction in Relativistic Magnetic Specular Transport}
\author{Lin Tao\\ \small Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We construct an exact fixed-time grazing fold for passive relativistic transport with a uniform magnetic field and specular momentum reflection in a three-dimensional ball. The fold lies in the interior of the full six-dimensional phase space. The reflection impulse survives composition to a common initial time, and a smooth nonnegative datum supported away from the wall yields a continuous solution with local Sobolev regularity exactly $W^{1,q}$ for $1\le q<2$, including logarithmic failure at $q=2$. A positive instantaneous kinetic distance to boundary grazing cannot regularize this interior singularity: it stays bounded away from zero at the observation point while its contact value tends to zero. The result concerns passive characteristics, not interacting kinetic equations.
\end{abstract}

\section{Model and statement}
The geometry of planar magnetic billiards includes internally tangent Larmor circles and trajectories without collisions \cite{robnik1985}. Tangencies can yield inverse-square-root growth of the boundary-to-boundary map Jacobian \cite[Sec.~4.2]{berglund1996}. We ask a different, fixed-time question: does the reflection singularity survive the free propagation before and after the collision, so that it is seen by a scalar solution measured strictly inside the container? Does a weight that is positive at the observation point prevent this loss of regularity?

In units of unit mass, charge, light speed and magnetic field magnitude, let $\Omega=\{x\in\R^3:|x|<2\}$ and set $e_3=(0,0,1)$. The exact passive transport equation and its specular boundary condition are
\begin{align}
 \partial_t f+\vhat\cdot\nabla_x f+
 (\vhat\times e_3)\cdot\nabla_p f&=0,
 &\vhat&=p/\gamma,\quad \gamma=(1+|p|^2)^{1/2},\\
 f(t,x,p)&=f(t,x,p-2(p\cdot n)n), &n&=x/2,\quad |x|=2.
\end{align}
There is no electric field, collision operator or feedback of $f$ on the magnetic field. Use a smooth defining function $\xi<0$ in $\Omega$ which agrees with $|x|-2$ near the wall, and let $W(p)$ be continuous, strictly positive and locally bounded above and away from zero. Consider the instantaneous kinetic distance
\begin{equation}
 \alpha(x,p)=\big[(\vhat\cdot\nabla\xi)^2-\xi W(p)\big]^{1/2}.
 \label{eq:alpha}
\end{equation}

\begin{theorem}
There are $T>0$, a phase point $z_\star\in\Omega\times\R^3$, a neighborhood $U\Subset\Omega\times\R^3$ of $z_\star$ and a smooth nonnegative datum $f_0\in C_c^\infty(\Omega\times\R^3)$ with the following properties.
There is a smooth phase coordinate chart $(\mu,y)\in(-\epsilon,\epsilon)\times Y$ on $U$, with $Y\subset\R^5$ an open box of positive volume. The exact backward trajectory from time $T$ has no impact on $\mu<0$, one specular reflection on $\mu>0$, and an identity reflection at grazing on $\mu=0$.
The characteristic solution is continuous on $U$ and
\begin{equation}
 f(T,\cdot)\in W^{1,q}(U)
 \quad\Longleftrightarrow\quad 1\le q<2
 \qquad (1\le q\le\infty).
 \label{eq:threshold}
\end{equation}
In chart coordinates the only unbounded first derivative has size comparable to $\mu^{-1/2}$ on the one-impact side. In particular the squared-gradient integral diverges logarithmically at $\mu=0$. The weight \eqref{eq:alpha} is bounded above and bounded away from zero throughout $U$; multiplication of the gradient by any fixed finite real power of $\alpha$ does not alter its integrability threshold. No finite uniform multiplicative comparison from the first reflected contact value of $\alpha$ to its terminal value is possible.
\end{theorem}

\section{A full phase-space grazing fold}
Let $\Phi_t$ denote the ambient free flow on $\R^6$ for $\dot x=p/\gamma$, $\dot p=p\times e_3/\gamma$. Since $\gamma$ is constant along such a flow, writing $\theta=t/\gamma$ gives the exact formulas
\begin{align}
 p(t)&=(p_1\cos\theta+p_2\sin\theta,\,
            p_2\cos\theta-p_1\sin\theta,\,p_3),\\
 x(t)&=x+\big(p_1\sin\theta+p_2(1-\cos\theta),\notag\\[-3pt]
     &\hspace{32mm}p_2\sin\theta-p_1(1-\cos\theta),\,p_3t/\gamma\big).
 \label{eq:helix}
\end{align}
Thus $\Phi_t$ and its inverse $\Phi_{-t}$ are smooth on all six coordinates. The specular map also preserves $\gamma$.

Consider the phase $z_g=(x_g,p_g)$ with $x_g=(2,0,0)$ and $p_g=(0,-1,0)$, and use time zero relative to this tangency. Its ambient trajectory is
\begin{equation}
 x(t)=\big(1+\cos(t/\sqrt2),-\sin(t/\sqrt2),0\big),\qquad
 p(t)=\big(-\sin(t/\sqrt2),-\cos(t/\sqrt2),0\big).
 \label{eq:base}
\end{equation}
It lies on a circle of radius one internally tangent to the sphere. Set
\[
 a=\pi/6,\qquad \tau=\sqrt2\,a,\qquad T=2\tau,
 \qquad z_\star=\Phi_\tau z_g,\quad z_i=\Phi_{-\tau}z_g.
\]
Both endpoint positions have squared norm $2+\sqrt3<4$. For a terminal phase $z=(x,p)$ near $z_\star$, define the free backward radial excess
\[
 F(s,z)=|\pi_x\Phi_{-s}z|^2-4,\qquad 0\le s\le T,
\]
where $\pi_x$ denotes position projection. On the selected phase,
\begin{equation}
 F(s,z_\star)=2\cos((\tau-s)/\sqrt2)-2,
 \quad F_{ss}(s,z_\star)=-\cos((\tau-s)/\sqrt2)\le-\sqrt3/2.
 \label{eq:conc}
\end{equation}
In addition $F(0,z_\star),F(T,z_\star)<0$ and $F_s(0,z_\star)>0>F_s(T,z_\star)$.
Smooth dependence and compactness of $[0,T]$ give a full open neighborhood with the same endpoint signs and $F_{ss}<-1/2$ for all $s$. The unique stationary time $s_c(z)\in(0,T)$ is a strict maximum and is smooth by the implicit function theorem. Define $\mu(z)=F(s_c(z),z)$.

Translating only the terminal position by $d e_1$ translates the entire free orbit. At $z_\star$ the critical point is $s_c=\tau$, with $F_s=0$ there. Consequently
\[
 \left.\frac{\dd}{\dd d}\mu(z_\star+(d e_1,0))\right|_{d=0}
 =2x_g\cdot e_1=4.
\]
Hence $\mu$ is a submersion at $z_\star$; we may use it as a first coordinate of a smooth chart $z=Z(\mu,y)$, $y\in\R^5$. All remaining momentum and position variables vary freely: the construction is not confined to the equatorial trajectories used to specify the base point.

Taylor's formula with an integral remainder is exact:
\begin{align}
 F(s,z)&=\mu(z)-(s-s_c(z))^2g(s,z),\\
 g(s,z)&=-\int_0^1(1-u)F_{ss}\big(s_c+u(s-s_c),z\big)\,\dd u>0 .
\end{align}
Near the critical time, $r=(s-s_c)\sqrt g$ is smoothly invertible as $s=s(r,z)$ with $r_s>0$; at the base critical point $r_s=1/\sqrt2$. For $\mu<0$ the entire free arc stays inside. On $\mu>0$ put $h=\sqrt\mu$; the first backward wall contact is exactly
\begin{equation}
 s_b=s(-h,z),\qquad F_s(s_b,z)=2h r_s(s_b,z)>0.
 \label{eq:hit}
\end{equation}
Strict concavity and the endpoint signs imply there is no earlier root. The second free root is not a physical return of the reflected arc.

Indeed, at the contact $(x_b,p_b)=\Phi_{-s_b}z$, $F_s=-4(p_b\cdot n_b)/\gamma$ with $n_b=x_b/2$. After specular reflection the backward radial derivative is the negative of this value, so the ensuing arc starts strictly inward. At the limiting tangent history the post-contact free continuation has radial-excess second derivative bounded by $-\sqrt3/2$ for the remaining interval of length $\tau$, by \eqref{eq:conc}. The bound is strictly negative also on a fixed slightly extended interval. The reflected phase and remaining time depend continuously on $(h,y)$ down to $h=0$, where the reflection is the identity. By shrinking the neighborhood, the actual post-contact free continuation has radial second derivative $<-1/2$ throughout the remaining time. Starting at zero with negative derivative, its radial excess remains negative. Therefore precisely one reflection occurs on the positive side, and no further contact needs to be included in the fixed-time map. At $\mu=0$ the grazing continuation is free because the reflection momentum change is zero.

We now choose a small chart product $(-\epsilon,\epsilon)\times Y$ whose closure maps strictly into phase interior, with compact $\overline Y$. All the strict estimates, chart derivative bounds and inverse Jacobian bounds hold uniformly on its closure after further shrinking.

\section{The reflection impulse at fixed time}
The backward map to time zero on the negative side is $G(z)=\Phi_{-T}z$. On the positive side the actual reflected map is
\begin{equation}
 H(z)=\Phi_{-(T-s_b)}\big(x_b,p_b+J\big),
 \qquad J=-2(p_b\cdot n_b)n_b=\gamma h r_s(s_b,z)n_b,
 \label{eq:H}
\end{equation}
where the last equality uses \eqref{eq:hit}. All factors admit smooth extensions in $h$ with $z=Z(h^2,y)$, including a smooth normal $x_b/|x_b|$ near the sphere. The negative $h$ extension is used only for differentiation, not as another physical branch. At $h=0$, $J=0$ and
\[
 \partial_hJ(0,y)=j(y)n_c(y),\qquad
 j(y)=\gamma\big(Z(0,y)\big)r_s\big(s_c,Z(0,y)\big)>0,
\]
where $(x_c,p_c)=\Phi_{-s_c}Z(0,y)$ and $n_c=x_c/2$.

The derivative of the hit time alone cannot establish a fixed-time singularity. To account for its contribution, subtract from \eqref{eq:H} the expression at the \emph{same} intermediate time but without the impulse. The latter is identically $G(Z(h^2,y))$ by the flow group law. Differentiation at $h=0$ gives
\begin{align}
 H(Z(h^2,y))-G(Z(h^2,y))&=h V(y)+O(h^2),\\
 V(y)&=D\Phi_{-(T-s_c)}(x_c,p_c)\,(0,j(y)n_c).
 \label{eq:V}
\end{align}
In this subtraction every common derivative of the intervening time and the contact phase cancels. The derivative $D\Phi$ is invertible, so $V(y)\ne0$. In particular at the base $j=\sqrt2/\sqrt2=1$ and $n_c=e_1$. Since $p_g\cdot e_1=0$, the energy factor $\gamma$ has zero first derivative for this momentum variation. Momentum rotation by the backward free angle $-a$ then shows that the $p_1$ component of $V$ is $\cos a=\sqrt3/2$ at the base.

\medskip
\noindent\textbf{Exact offset-circle check.}
The coefficient in \eqref{eq:V} also follows directly from the real reflected trajectory. Translate terminal position by $d e_1$, $d>0$ small, so the free circle has center $(L,0,0)$, $L=1+d$, and radius one. Its maximum radial excess is $\mu=(L+1)^2-4$. At first backward contact the angle $\theta\in(0,a)$ satisfies
\[
 C=\cos\theta=\frac{3-L^2}{2L},
 \qquad S=\sin\theta=\sqrt{(1-C)(1+C)}.
\]
The contact normal is $(L+C,-S,0)/2$ and $p_b=(-S,-C,0)$. Their dot product equals $-LS/2$, so the reflection impulse is $LS n_b$. Specular reflection preserves $\gamma$; propagation to the common initial time has angle $-(a+\theta)$. The difference in initial first momentum between the reflected and unreflected paths is exactly
\begin{align}
 \Delta p_1
 &=\tfrac{LS}{2}\big[(L+C)\cos(a+\theta)+S\sin(a+\theta)\big]\notag\\
 &=\tfrac{LS}{2}\big[L\cos(a+\theta)+\cos a\big].
\end{align}
Because $1-C=\mu/(2L)$, one has $LS/\sqrt\mu=\sqrt{L(1+C)/2}\to1$ as $d\downarrow0$, proving
\[
 \lim_{d\downarrow0}\frac{\Delta p_1}{\sqrt\mu}=\frac{\sqrt3}{2}.
\]
This calculation checks the sign and the surviving coefficient without any differentiation of the impact time. The full six-dimensional proof is provided by \eqref{eq:V}, not by this special family alone.

\section{A compatible datum and the sharp regularity threshold}
Choose a smooth nonnegative cutoff $\chi$ compactly supported in phase interior, identically one near $z_i$. Put
\[
 f_0(x,p)=\chi(x,p)\big(2+p_1-\tfrac12\big)^2.
\]
It vanishes throughout a spatial collar of the wall and satisfies the initial specular boundary condition there, including derivative compatibility of every finite order. At $z_i$, $p_1=1/2$ and $\dd f_0(V)=4\cos a=2\sqrt3>0$. Shrink the chosen neighborhood so both initial maps land in the region $\chi=1$, and so $\dd f_0(G(Z(0,y)))V(y)$ is bounded uniformly away from zero.

For time $T$ the actual characteristic solution is
\[
 f(T,Z(\mu,y))=
 \begin{cases}
 f_0(G(Z(\mu,y))), &\mu\le0,\\
 f_0(H(Z(\mu,y))), &\mu>0.
 \end{cases}
\]
Transport along the proven arcs gives the homogeneous equation on either side of reflection and specular identification at the contact; the two formulas agree at grazing. The positive-side expression is smooth in $(h,y)$ down to $h=0$, with $h$ derivative bounded above and strictly below by positive constants, by \eqref{eq:V}. Thus, on $0<\mu<\epsilon$,
\begin{equation}
 c_1\mu^{-1/2}\le
 \left|\partial_\mu \big(f(T,Z(\mu,y))\big)\right|
 \le C_1\mu^{-1/2},
 \label{eq:cusp}
\end{equation}
using $\partial_\mu=(2\sqrt\mu)^{-1}\partial_h$. All five $y$ derivatives are bounded, as are all first derivatives on the negative side.

These pointwise derivatives on the two open subdomains are the weak derivatives throughout the chart. To see this, integrate by parts separately on $\mu>\eta$ and $\mu<-\eta$ against a compactly supported smooth test function. The boundary terms on the two artificial faces cancel in the limit $\eta\downarrow0$ because the traces coincide continuously. The pointwise derivative bound in \eqref{eq:cusp} is locally integrable, so the volume terms converge to the indicated classical derivatives on the two subdomains. Smooth changes of chart preserve the Sobolev integrability because the derivative matrices, inverses and Jacobian determinants have uniform bounds on this small box.
In particular for finite $q\ge1$ the positive-side singular contribution is comparable to
\[
 |Y|\int_0^\epsilon \mu^{-q/2}\,\dd\mu,
\]
which is finite exactly for $q<2$. For $q=2$ truncation at $\eta>0$ yields divergence of order $\log(\epsilon/\eta)$ for the squared-gradient integral. The lower bound in \eqref{eq:cusp} also excludes an essentially bounded gradient. This proves \eqref{eq:threshold}.

\section{Why an instantaneous weight fails}
On the compact phase region $\overline U$ the defining function is bounded strictly below zero and $W$ has a positive lower bound. Consequently $\alpha$ in \eqref{eq:alpha} is bounded away from zero and bounded above; a fixed power of this weight leaves the gradient threshold unchanged. For example, the frequently useful positive radial structure
\[
 W(p)=1+2\kappa_{\max}|\vhat|^2+\frac{2|\vhat|}{\gamma},
 \qquad \kappa_{\max}=\tfrac12,
\]
satisfies the hypotheses on every bounded momentum region in this fixed model.

There is an additional direct comparison failure. At the first contact of the one-reflection history,
\[
 \alpha(x_b,p_b)
 =|p_b\cdot n_b|/\gamma
 =h r_s(s_b,z)/2\longrightarrow0
\]
as $h\downarrow0$. The terminal value of $\alpha$ stays strictly positive. Thus no finite uniform constant can bound the terminal value by a multiple of the contact value, even approaching grazing from transverse impacts. An additive bound on the change of $\alpha$ along characteristics is not a substitute for multiplicative comparability, nor does it control the remote reflection derivative. The singularity comes from the interior locus of grazing histories rather than from a vanishing instantaneous boundary weight at the observation point. This completes the proof.

\paragraph{Relation to previous work and scope.}
The orbit geometry and inverse-square-root impact-map mechanism are known in planar magnetic billiards \cite{robnik1985,berglund1996}. The argument here identifies the actual fixed-time scalar cusp, in an open six-dimensional relativistic phase region, and shows precisely how it obstructs an instantaneous weighted gradient. Positive weighted estimates for kinetic equations with external forces are available under additional geometric hypotheses: for example, Cao \cite[Eq.~(1.9), Lemma~3, Theorem~1]{cao2020} requires a strictly positive outward normal component of the prescribed position- and time-dependent force. Our velocity-dependent magnetic force has inward normal component at the tangent phase $p_g\times e_3/\gamma=-e_1/\sqrt2$ and does not satisfy that condition. The result is therefore not a contradiction of that theorem. No global regularity estimate, self-consistent electromagnetic field, nonlinear collision dynamics or field-uniform limiting statement is asserted.

\paragraph{Reproducibility.}
The accompanying two symbolic diagnostics (Python 3 and SymPy; files in the accompanying ancillary directory) reproduce the exact helix, translation rank, impulse coefficient and offset-circle identities. The analytic strict-concavity, smooth-chart and integrability arguments above do not rely on numerical sampling or the diagnostics.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.


\begin{thebibliography}{9}
\bibitem{robnik1985}
M.~Robnik and M.~V.~Berry,
Classical billiards in magnetic fields,
\emph{J. Phys. A: Math. Gen.} \textbf{18}, 1361--1378 (1985).
\href{https://doi.org/10.1088/0305-4470/18/9/019}{doi:10.1088/0305-4470/18/9/019}.
\bibitem{berglund1996}
N.~Berglund and H.~Kunz,
Integrability and ergodicity of classical billiards in a magnetic field,
\emph{J. Stat. Phys.} \textbf{83}, 81--126 (1996).
\href{https://arxiv.org/abs/chao-dyn/9501009}{arXiv:chao-dyn/9501009}.
\bibitem{cao2020}
Y.~Cao,
Rarefied gas dynamics with external fields under specular reflection boundary condition,
\href{https://arxiv.org/abs/2006.13000}{arXiv:2006.13000} (2020).
\end{thebibliography}
\end{document}